\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[margin=26mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{fancyhdr}
\definecolor{ink}{HTML}{115E59}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Counterexamples to Frankl's union-closed sets conjecture need at least 653 sets},
 pdfauthor={Shenhao Huang},pdfkeywords={union-closed sets, Frankl conjecture, entropy, finite certificates}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\rev}{33c3f9a86779084b33ac42a5543cdb409d1313da81182f1f7f78f83fa2894460}
\newcommand{\src}[2]{\href{https://github.com/shenhuang343/frankl/blob/\rev/#1}{#2}}
\title{Counterexamples to Frankl's union-closed sets conjecture need at least 653 sets}
\author{Shenhao Huang}
\date{28 December 2026}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\F}{\mathcal F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ph}{\varphi}
\newcommand{\ep}{\varnothing}
\newcommand{\Rstar}{R_{\ast}}
\newcommand{\targ}{T_{\ast}}
\newcommand{\pos}[1]{\left(#1\right)_+}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Counterexamples to Frankl's union-closed sets\\[4pt]
conjecture need at least 653 sets\par}
\vspace{12pt}
{\large\href{https://orcid.org/0009-0009-0442-9959}{Shenhao Huang}}\par
\vspace{4pt}28 December 2026
\end{center}
\begin{abstract}
We give a computer-assisted argument that a finite union-closed family with
nonempty union and at most 652 members has an element in at least half its
members. In a counterexample at least three distinct incidence columns must
each have degree at least 326. The critical case is a minimum counterexample
on fifteen columns with 601 to 651 members. After a prefix of at most three
columns we use six or seven free columns at the end of an entropy chain.
A failed lower bound on the total entropy gain imposes simultaneous upper
bounds on conditional input entropies. Testing their sum against the entropy
of the tilted input closes the remaining cases. This route needs no theorem
excluding every counterexample on fifteen points. The finite certificates
and partial Lean formalizations are linked below. This primarily AI-generated manuscript has not undergone independent human peer review.
\end{abstract}

\section{The bound and its dependencies}
Let $\F$ be a finite family of distinct finite sets, closed under pairwise
union, with $\Omega=\bigcup\F\ne\ep$. Write $m=|\F|$ and
$\deg(i)=|\{A\in\F:i\in A\}|$. Call a member a \emph{row} and the vector
$(\ind_{i\in A})_{A\in\F}$ a \emph{column}. A strict counterexample to
Frankl's conjecture satisfies $2\deg(i)<m$ for every $i\in\Omega$.

\begin{theorem}\label{thm}
Every strict counterexample has at least $653$ members. At least three
distinct nonzero columns have degree at least $326$.
\end{theorem}

Entropy growth under independent unions, used by Gilmer~\cite{gilmer}
and Chase and Lovett~\cite{chase}, also yields finite size restrictions.
Long~\cite{long} developed a tilted input law, row estimates and entropy
comparisons on short prefixes for this purpose. We use those methods and
some of his numerical parameters. This paper reorganizes the size argument
in the author's archive~\cite{archive}, focusing on how to avoid assuming
the fifteen-point exclusion in the passage from small grounds to 653.
The linked proofs and finite calculations are part of the argument.
The separate 701-set bound in
\src{rows/lift.md}{the extended calculation} remains conditional on
the fifteen-point exclusion and its local inputs. The unrestricted
conjecture remains open.

Suppose there is a strict counterexample with at most $652$ rows. Minimize
$m$ globally and then $n=|\Omega|$. Merging equal columns preserves the
rows and all retained degrees, so the columns are distinct. If $m$ is
even, deleting an inclusion-minimal row preserves closure and leaves
degrees at most $m/2-1$, a contradiction. Here $m>2$ by strict failure,
so the union after deletion is nonempty. When needed, replace a minimal
row by $\ep$. This preserves strict failure and closure. Minimality rules
out losing or identifying columns. Henceforth
\[
 \ep\in\F,\qquad m=2d_*+1,\qquad \deg(i)\le d_* .
\]
A singleton row would inject the omissions of its point into the occurrences
by union. A pair row would inject the rows missing both points into the
rows containing both, forcing the degree sum to be at least $m$.
Thus both types of rows are absent.

Mark $M_i=\bigcup\{A\in\F:i\notin A\}$. Its missing points are those
whose columns are contained in column $i$, with containment understood
as containment of supports. These marks are distinct proper rows. None is
empty since at least two distinct rows miss $i$. A maximal column occurs
in all marks except its own and in $\Omega$, so $n\le d_*$.

\begin{center}
\small
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Columns & Odd $m$ & Final bits & Direct & Other boxes & Calculation\\
\midrule
15 & 31--559 & 6 & 682 & 1,119 & \src{rows/range.md}{Stage 0}\\
15 & 561--599 & 6 & 608 & 1,193 & \src{rows/range.md}{Stage 1}\\
16--308 & 33--617 & 7 & 600 & 1,201 & \src{rows/range.md}{Stage 2}\\
16--319 & 619--639 & 7 & 579 & 1,222 & \src{rows/range.md}{Stage 3}\\
16--325 & 641--651 & 7 & 564 & 1,237 & \src{rows/weighted.md}{Weighted estimate}\\
15 & 601--651 & 6 or 7 & 579 & 1,236 & \src{rows/fifteen.md}{Fixed dimension}\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The table lists every remaining possibility once $n\ge15$ is known.
The direct column counts parameter boxes excluded before the final bits are
used. In the first five lines we take the local inequalities and
calculations on the indicated ranges from the linked arguments. Their
earlier conclusions about minimum size or dimension play no role here.
In particular, applying a calculation for $n\ge16$ is legitimate only
within that case. We never minimize subject to a lower bound on $n$.

\section{Structural inputs}
\paragraph{Small grounds.}
We use two finite results from~\cite{archive}. In each result a minimum is
taken separately under an \emph{upper} bound on the number of columns,
so projections and deletions used in proving the structural lemmas
preserve the restriction.

First, the \src{rows/small.md}{proof through thirteen points} uses
$m>1+12n$ for $m\le4096$ from the \src{dozen/README.md}{column estimate}.
For $n\le6$ this already contradicts $m\le2^n$. For $7\le n\le13$, the
first four sections of the minimum-shadow order, with
$q=(.0335,.0100,.0237,.0890)$, give
\[
 \tfrac76m+n-\tfrac76\le n+\sum_{s=1}^4 2^{n-s}q_s+
 \sum_{s=5}^{n-2}(s-4)\left\lfloor 2^{n-s}/3\right\rfloor .
\]
The \src{rows/four.py}{692-leaf check} gives odd upper bounds
$3,9,23,51,107,227,465$, respectively. Only $n=12,13$ remain,
with $147\le m\le465$. Five free final columns suffice for
\src{rows/small.cjs}{the size calculation} on this rectangle.
Of 1,801 boxes, 953 pass directly and 848 require six choices of the
number of low-entropy positions.

Second, the \src{rows/fourteen.md}{proof on fourteen points} uses the
first eight sections of the same order and enumerates the family $P$
of rows contained in the last six points. At a step with $r$ remaining
points $V$, choose $i$ to minimize the size of
\[
 U_i(V)=\{Y\subseteq V:\exists A\in\F,\ i\in A\subseteq Y\}.
\]
The \src{audit/density-zh.md}{ordering lemma} gives $3|U_i(V)|<2^{r-1}$.
Starting at the final two points, extend by one point at a time, checking
closure, the shadow rule and local restrictions on triples and five-sets.
The \src{rows/six.py}{enumeration up to permutation} leaves 10,607 classes.
An \src{rows/six_audit.py}{ordered enumeration} gives 129,002 families.
The \src{rows/six.json}{120 local weight certificates} eliminate patterns
by fixing every outside coordinate and summing weighted degrees within
each resulting layer. Each layer is closed under union and under adjoining
internal rows. To bound its total signed weight below one can close just
its negative-weight members under these operations. Adding back the
omitted members cannot decrease the total. This yields
\[
 \sum_{A\in P}(107-16|A|)\le602,\qquad
 8m+99\le4316+602 .
\]
Thus $m\le601$ by parity. The column estimate gives $m\ge171$ and
\src{rows/fourteen.cjs}{the fourteen-column calculation} excludes
$171$--$539$, $541$--$579$ and $581$--$601$ using six final positions.
It uses the entropy estimates below with its own parameters and does
not require any prior lower bound of 601. This proves $n\ge15$.

\paragraph{Free sets.}
A set of columns is \emph{free} if it contains no nonempty row. The
\src{free/README.md}{free-set theorem} of~\cite{archive} gives a free six
in any twelve points and a free seven in any thirteen for $m\le900$.
We also use its \src{free/trace.md}{local counting refinement}. If twelve
points contain no free seven, at least 186 rows including $\ep$ lie
entirely within those twelve. These statements concern containment
before projection.

\paragraph{Edges.}
A complete edge in direction $i$ is a pair of rows $A,A\cup\{i\}$ with
$i\notin A$. Call $A$ its base. Use the direction properties of
Long~\cite[Lemmas 4 and 11]{long} in the
\src{rows/directions-zh.md}{form proved for a global minimum}.
Each direction has at least five complete edges, including the one
based at $M_i$. Every other base is ordinary, meaning neither $\ep$
nor the top nor a mark. Indeed adding $i$ to $M_j$ for $j\ne i$
would contradict maximality of $M_j$ among rows missing $j$.

For nonnegative weights $w_i$ summing to one, supported on maximal
columns, set $s(A)=\sum_{i\in A}w_i$ and
$\sigma=\sum_i w_i(d_*-\deg(i))$. If there are five or six edges,
four distinct ordinary bases $A,D,B,C$ satisfy
\begin{equation}\label{directions}
 s(B)+s(C)-\tfrac12(s(A)+s(D))+\tfrac12\sigma\ge 1-w_i .
\end{equation}
With five, $A\subsetneq D\subsetneq B,C\subsetneq M_i$ and
$B\cup C=M_i$. Then the same inequality holds without $\sigma/2$.

\section{A row inequality with an exceptional empty row}
All logarithms are natural. Put $F(s)=\exp(-1.78s-3.27s^2)$ and choose
the weights above to minimize $\E_U\int_{s(A)}^1 F(t)\,dt$, where $U$
is uniform on $\F$. Use $L=1$ in the first five lines of the table
and $L=1.46$ in its final line. Define
\[
 f_{\ep}=L,\qquad f_A=F(s(A))\quad(A\ne\ep),\qquad
 mh=\sum_A f_A,\qquad \nu(A)=f_A/(mh).
\]
Let $X,Y$ be independent with law $\nu$, let $\pi$ be the law of
$Z=X\cup Y$, and write
\[
 p=\E s(X),\qquad q=1-p,\qquad W=\E s(X)^2,\qquad
 \lambda=\ph q,\qquad \ph=(1+\sqrt5)/2.
\]
The one-sided derivative toward any maximal column gives
$\E_{A\sim U} F(s(A))\ind_{i\in A}\le\E_U F(s)s$, with the expectations here
taken over uniform rows. The exceptional numerator affects neither
side. Every column is contained in a maximal one, so its probability
under $\nu$ is at most $p$, with equality on the support of the weights.
Monotonicity gives $p\le\E_U s<1/2$. Jensen's inequality gives
$h\ge e^{-5.05/2}>.07$. Also $F(s)\le1/(1+s)\le1-s/2$ and
$\sum_A s(A)\ge5$ by the edge count, so $h<1$. We have $p^2\le W\le p$
and
\begin{equation}\label{entropy}
 H(X)=\log(mh)+1.78p+3.27W-\frac{L\log L}{mh},\qquad
 m\pi_{\ep}=\frac{L^2}{mh^2}.
\end{equation}

Write $G=H(Z)-\lambda H(X)$ and $G_I=H(Z_I)-\lambda H(X_I)$ for
a list $I$ of columns. For any order, let $b,b'$ denote the input and
output conditional entropies of one position given the respective
earlier positions. If $x$ is the conditional probability of input
absence and $y$ an independent copy, conditioning on both input
histories gives $b'\ge\E h_2(xy)$, where $h_2$ is binary entropy.
Chase and Lovett~\cite[Corollary 3.2]{chase} give
\[
 h_2(xy)\ge\tfrac{\ph}{2}\{xh_2(y)+yh_2(x)\}.
\]
Thus $\Delta=b'-\lambda b\ge0$ since $\E x\ge q$. The quantitative
remainder of~\cite{archive} is unnecessary.

Draw columns $i,j$ independently with weights $w$, and put
$T=T_{ij}=\Pr(i\in X,j\notin X)$. Equal marginals on the support give
\begin{equation}\label{moments}
 \E T=p-W,\quad \E s(Z)=2p-p^2,\quad
 \E s(Z)^2=p^2+2qW+\E T^2,
\end{equation}
the last by averaging $1-2q^2+(q-T)^2$.

\paragraph{Auxiliary moments.}
The certificates use functions satisfying
$\E P_j(s(Z))\ge2h\E H_j(s(X))-h^2\xi_j$.
For $P_j=e^{-bs}$, $b>0$, take $H_j=ae^{-ds}$ and
$\xi_j=a^2e^{(b-d)^2/b}$. Draw a Poisson number $K$ of columns of mean
$b$ with replacement according to $w$. If $Q$ is the conditional
probability that $X$ misses them all, expand the nonnegative expectation
of $(Q-ah e^{b-d}(d/b)^K)^2$.

For $P_j=(1-s)^k$, put $f=1-s$, $D_k=\binom k2$ and take
\[
 H_j=af^k+D_k(a'/14)sf^{k-1},\qquad
 \xi_j=a^2+(n-1)D_k(a'/14)^2 .
\]
Decompose $(\sqrt{w_i}\ind_{i\notin X})_i=f_X(\sqrt{w_i})_i+z_X$
orthogonally. Then $\|z_X\|^2=s_X f_X$, where $s_X=s(X)$ and
$f_X=1-s_X$. Expand $f_Z^k=(f_X f_Y+\langle z_X,z_Y\rangle)^k$.
Each expected term is a nonnegative multiple of a squared tensor norm.
Keep orders zero and two, using rank at most $n-1$ for the second
moment matrix, to obtain
\[
 \E f_Z^k\ge(\E f_X^k)^2+
 \frac{D_k}{n-1}(\E s_Xf_X^{k-1})^2 .
\]
Take tangents at $ah$ and $(n-1)a'h/14$ respectively.

\paragraph{Slack on rows.}
For each box in $(p,h,W)$ use coefficients with $B,t,r_0,\beta_j\ge0$.
Set
\begin{align*}
 P(s)&=c+As-Bs^2+\sum_j\beta_jP_j(s),\qquad V(s)=e^{P(s)},\\
 J(s)&=V(s)-ts-F(s)\left(z+us+vs^2+2\sum_j\beta_j H_j(s)\right).
\end{align*}
Take $c_0\ge\sup J$, $c_2\ge\sup_s[J(s)-r_0(1-s)]$ on $[0,1]$.
Put $g(s)=c_0-J(s)$, $\ell(w)=c_2+r_0w-J(1-w)$ and
$D_0=z+2\sum_j\beta_j H_j(0)$. Since $s(M_i)=1-w_i$, define
\begin{align*}
 mQ_m&=d_*t+(m-n-2)c_0+nc_2+J(0)+J(1)+r_0-(L-1)D_0,\\
 mD_J&=t\sigma+\sum_{A\ {\rm ordinary}}g(s(A))+\sum_i\ell(w_i).
\end{align*}
Then $D_J\ge0$ and $Q_m-D_J=\E_U(J+ts)-(L-1)D_0/m$.
This adjustment changes the expression at just the empty row, including
when other rows have score zero.

Let $D(x,y)=x\log(x/y)-x+y$ with the continuous value at $x=0$.
Write $R=\sum_A D(\pi_A,V(s(A))/m)=R_0+\Rstar$, separating $\ep$
from the nonempty rows. Closure ensures $\sum_{A\in\F}\pi_A=1$.
Expanding $R$ gives
$0=1+H(Z)-\log m+\E P(s(Z))-\E_U V+R$.
Substituting the moments cancels the $H_j$ terms and gives
\begin{equation}\label{master}
\begin{aligned}
 0\ge{}&1+\lambda H(X)-\log m+c+A(2p-p^2)-B(p^2+2qW)\\
 &-h^2\sum_j\beta_j\xi_j-h(z+up+vW)-Q_m\\
 &+G+R_0+\Rstar+D_J-B\E T^2 .
\end{aligned}
\end{equation}

\section{The prefix and the choice of final columns}
Write $m_0,M$ for the extreme sizes in a line of the table and use
subscripts $-,+$ for box endpoints. Let $I$ be a list of at most three
positive-weight columns. Repetitions count once in the reading order.
Put $H_I=H(X_I)$, $x=\Pr(X_I=0)$. On designated triples the certificate
uses
\begin{equation}\label{reserve}
 G_I^*=G_I-d\pos{H_0-H_I}-c_*\ind_{\{x\ge .200\}},
 \qquad d=.00132 .
\end{equation}
Here $H_0,c_*\ge0$ are local to the comparison. On unadjusted lists set
$G_I^*=G_I$. Include the empty list with value zero. Choose $I$
maximizing $G_I^*$ over the lists in the comparison and write
$\Gamma^*=G_I^*$. This choice precedes all subsequent ordering decisions.

\paragraph{A finite prefix estimate.}
Let $\mu=p-W$ and $D=\max T_{ij}$ on the support. The two simplest
modes use $\Gamma^*\ge0$ or the gain on a pair at distance $D$.
The latter is
\[
 H(a,q^2-a,q^2-a,1-2q^2+a)-\lambda H(q-D,D,D,p-D),
 \quad a=(q-D)^2 .
\]
We have $\E T^2\le D\mu-(D-1/3)_+(\mu-D/2)_+$.
Indeed, distances above $1/3$ form a triangle-free graph since each
row separates at most two pairs of a triple. If $u_i$ is the weight
of the neighbors of $i$, then $u_i+u_j\le1$ on edges. Averaging yields
$2(\sum_i w_i u_i)^2\le 2\sum_i w_i u_i^2\le\sum_i w_i u_i$, hence
$\Pr(T>1/3)\le1/2$. Combine $T^2\le DT$ with
$T^2\le T/3+\ind_{\{T>1/3\}}D(D-1/3)_+$.

The remaining modes use the
\src{rows/triples-zh.md}{three-column comparison lemma} of the archive,
in the form
\begin{equation}\label{triple}
 \Gamma^*-B\E T^2\ge-BC\mu-a(p)
\end{equation}
for a tabulated threshold $C$ and affine function $a$. It is a finite
input on specified intervals of $p$ and, where required, $\mu$.
The \src{rows/triples.cjs}{base checks} cover 104 comparisons. Extensions
check the parent domain and quadratic coefficient. A modified comparison
must be verified with its deductions in place. In the signed tests the
quantity substituted is $\max(0,G_I^*)$, since the tested expression is
nonincreasing in its nonnegative argument. To bound the first deduction,
take an affine upper tangent $U$ to $H_I$ and a lower bound $U_-$ on that
tangent throughout a cell. Since $\lambda\ge d$,
\[
 -\lambda H_I-d\pos{H_0-H_I}\ge -\lambda U-d\pos{H_0-U_-}.
\]
With triple intersection probability $y$ and three pair distances $d_i$,
inclusion-exclusion gives $x=1-\sum_i d_i-y$. Retain the entire second
deduction on a cell unless its upper bound on $x$ is below $.200$.
The \src{rows/eighth.md}{adjusted comparisons} use only triples with at
least two distinct active columns when the second deduction is needed.

\paragraph{The target.}
The tangent to $D(a,b)$ at $a=e^{-v}b$ gives
$D(a,b)\ge (1-e^{-v})b-va$. Hence for $v\ge0$
\[
 MR_0\ge mR_0\ge(1-e^{-v})V(0)-vL^2/(m_0 h_-^2).
\]
Use this and the prefix estimate in \eqref{master}. Define $\targ$ as an
upper bound on minus $M$ times the resulting lower estimate, leaving out
$G-G_I+\Rstar+D_J+G_I-G_I^*$. Consequently a contradiction follows from
\begin{equation}\label{target}
 \mathcal L=M(G-G_I+\Rstar+D_J+G_I-G_I^*)>\targ .
\end{equation}
If $\targ<0$, all remaining terms are nonnegative and the box is finished.

The \src{rows/range.cjs}{range checker} minimizes the size-dependent
part over every odd $m$ in the range. For variable dimension, each
additional column contributes $(c_0-c_2)/m$ to the row estimate and
costs $h^2\sum_j\beta_j(\xi_j(n+1)-\xi_j(n))$ in the moment estimate.
Use $m=M$ for the first term when $c_0\ge c_2$, and $h=h_+$ for the cost.
Accumulate any negative difference over the full dimension interval.
At $n=15$ count exactly fifteen marks and use $\xi_j(15)$.
When $L=1.46$, the scaled change in the right side of
\eqref{master}, apart from the separate empty divergence, at fixed
$p,h,W$ is
\[
 \frac{M}{m}\left((L-1)D_0-\lambda L\log L/h\right).
\]
For a lower bound $a$ on the bracket take $\min(a,Ma/m_0)$.

\paragraph{The last line of the table.}
Fix $n=15$, $m_0=601$ and $M=651$. Place the chosen prefix first
and a free set of $k$ positions last. At least $15-3-k$ positions
remain between them. The zero input history at any final position
then comes only from $\ep$. The following choices cover the
\src{rows/fifteen.cjs}{box tests}.
\begin{itemize}
\item When six positions suffice, use twelve columns outside the prefix
and take a free six. The simple modes with at most two prefix columns
can use a free seven in thirteen columns.
\item In boxes testing both lengths, take seven for an empty prefix or
an unadjusted pair. On an adjusted triple with $x\ge.200$, use six
at the reduced target $\targ-Mc_*$ by \eqref{reserve}.
\item On an adjusted triple with $x<.200$, choose twelve columns outside
$I$. If they contain a free seven, use it at target $\targ$. Otherwise
there are at least 185 nonempty internal rows. Each is ordinary since
it misses two distinct active columns.
\end{itemize}

In the last alternative the internal rows satisfy
$\sum F(s)\le .200Mh_+-L$ and $\sum m\pi_A\le .040M$ since
$\Pr(Z_I=0)=x^2$. For $v,t'\ge0$ and
$0\le b_*\le\inf_s(V(s)+g(s)+t'F(s))$, the same divergence tangent gives
\begin{equation}\label{zero}
 M(\Rstar+D_J)\ge(1-e^{-v})\{185b_*-t'(.200Mh_+-L)\}-.040Mv.
\end{equation}
The certificate tests this bound alone against $\targ$, without adding
any suffix contribution. In the first five lines of the table we can
take the indicated free set directly outside any three-column prefix.

\section{Estimating the remaining entropy gain}

\subsection{Choosing low-entropy positions}
Choose positions backwards from the end. A remaining final position
is eligible if its input entropy, conditioned on all columns except
itself and the already chosen positions, is below the next threshold
$\theta_j$. Choose a lightest eligible position. Stop when none exists.
The thresholds are nonincreasing. Removing conditions can only increase
entropy, so the selected weights are nondecreasing in selection order.
Call these $r$ positions low and number them $1,\ldots,r$ backwards.
Every other final position has entropy at least the next threshold when
read. For the fixed fifteen-column calculation the threshold lists are
\[
\begin{array}{ll}
 k=6 & (.038,.037,.036,.035,.032,.027),\\
 k=7 & (.037,.037,.037,.036,.035,.032,.026).
\end{array}
\]
The weighted calculation at $n\ge16$ uses the second list.
Stages 0--3 take the first $k$ entries of
$(.026,.025,.024,.022,.020,.019,.017)$.

\paragraph{A scalar bound.}
For $a(x)=h_2(x)/x$ the \src{rows/verification.md}{scalar checks}
certify lines $(c',k')$ with $0\le c'<.38196$ and
$a(x^2)\ge a(x)(\ph+c'-k'a(x))$ on $0<x<1$.
Let $x$ again denote the conditional absence probability of a bit,
$d_x=\Pr(x=1)$ and $Q=1-p_+$. For any
$0\le d'\le\min(d_x,Q)$ we have
\begin{equation}\label{scalar}
 \Delta\ge b\{.38196d'+c'(Q-d')-k'b\}.
\end{equation}
Indeed the two cross terms with $x=1$ give $2d_x b$.
If $b>0$, reweight histories with $x<1$ by $x$, normalizing by
$v=\E x-d_x$. The new variable $R$ satisfies $\E a(R)=b/v$.
For $0<c\le1$, $a(cx)$ is convex as a function of $a(x)$.
The derivative ratio $\log(1-cx)/(c\log(1-x))$ is the average of
$c^{j-1}$ with weights proportional to $x^j/j$, nonincreasing in $x$,
while $a(x)$ decreases. Two applications of Jensen give
$\E a(RR')\ge a(t^2)$ for independent copies and $a(t)=b/v$.
Adding $v^2 a(t^2)$ to the cross terms and using
$\E x\ge q\ge Q$ and $2-\ph>.38196$ proves \eqref{scalar}.
The case $b=0$ follows directly.

On a free suffix, $d_x\ge L/(Mh_+)$. In addition, pooling the input
history pairs $(0,a),(a,0),(a,a)$ for a nonzero history $a$ improves
the output bound. Write $\alpha_a$ for its probability and $x_a$ for
its conditional absence probability. The two groups have masses
$2L\alpha_a/(mh)$ and $\alpha_a^2$, and probabilities $x_a,x_a^2$.
Concavity of $h_2(x)+2x^2$ gives an extra amount $J'$ with
\[
 mJ'\ge 2\sum_{a\ne0}
 \frac{\alpha_a x_a^2(1-x_a)^2}{1/(m\alpha_a)+h/(2L)} .
\]
At most $m/2$ histories have both values possible. Cauchy--Schwarz
and $h_2(x)\le\log 2-1/2+2x(1-x)$ give
$MJ'\ge(b-.194)_+^2/(1+h/L)$.
For several high positions the
\src{rows/advance.md}{simultaneous estimate} also bounds the entropy of
$j$ chosen bits on a history containing $t$ rows by
$\log\min(t,2^j)$. The recursion takes the smaller of the bound with
all entropies at least $.450$ and the bound with one below $.450$
and one fewer position, retaining the separate single-bit bounds as
well. In these calculations the quadratic penalty uses $h_+/L$.

\paragraph{Ambiguous histories.}
Let $\omega=\sum_{j=1}^r w_j\in[l,u]$ and let $w_+$ bound the current
weight above. At step $j$ the weight still unread, including this bit,
is at most $\tau=\min(jw_+,ju/r)$ by the order of selection. Put
\[
 \HH(a,b)=(a+b)\log(a+b)-a\log a-b\log b,\qquad
 v(t)=\exp(-8.32t+3.27t^2).
\]
For simultaneous ceilings $b_i\le y_i$ on the low positions,
\begin{equation}\label{amb}
 \E[x\ind_{\{x<1\}}]\le
 b/\HH(1,v(\tau))+.722\sum_{i<j}y_i .
\end{equation}
Indeed no ambiguous history contains the empty row. Its input masses
have pairwise ratios at least $v(\tau)$ since scores differ by at
most $\tau$. If its absent mass is $a$ and its largest absent row
has mass $ca$, the present mass is at least $ca\,v(\tau)$.
The current entropy thus includes at least $ca\,\HH(1,v(\tau))$.
The entropy remaining on the absent side is at least
$2a(\log 2)(1-c)$ by decomposing the sorted conditional distribution
into uniform initial segments and using
$\log k\ge2(\log2)(1-1/k)$. Sum over histories and use
$.722\cdot2\log 2>1$. Subtracting the right side of \eqref{amb}
from $Q$ gives another lower bound on $d_x$.

\subsection{Using complete edges jointly}
A local trial first obtains a slope $\Delta\ge z b$ by
\eqref{scalar} and \eqref{amb}. For a common fraction $\eta=1/T_0$
of output entropy and $\bar\lambda=\ph(1-p_-)$ this gives
\[
 \Delta\ge\eta b'+\alpha b,\qquad
 \alpha=(1-\eta)z-\eta\bar\lambda .
\]
When $\alpha<0$ use $\alpha b\ge\alpha y_j$.
For a positive coefficient the input entropy can be bounded below
by conditioning on every other column. Each complete edge then
contributes $\HH(F(s),F(s+w))/(mh)$ for its base score $s$ and
direction weight $w$.

\paragraph{Weighted refinement.}
The \src{rows/weighted.md}{weighted calculation} uses
$K_g(x)=\min(h_2(x),g(1-x))$ with a scalar $g>0$.
The kernel
\[
 L_1(x,y)=xh_2(y)+yh_2(x)-h_2(xy)
 =\sum_{k\ge1}\frac{(x-x^{k+1})(y-y^{k+1})}{k(k+1)}
\]
is positive semidefinite by the logarithm series. The 60 diagonal
checks give, for the selected $t>0$ and $A>D>0$,
\[
 L_1(x,x)\le (x+t h_2(x))\{A h_2(x)-(A-D)K_g(x)\}.
\]
The first $x$ on the right may be replaced by $x\ind_{\{x<1\}}$.
Let $U$ bound the mean of that first factor, using \eqref{amb} and
$t y_j$, and write $k_g=\E K_g(x)$. Cauchy--Schwarz for the kernel
and the arithmetic-geometric mean inequality give
$b'\ge2\E[x]b-U(Ab-(A-D)k_g)$ by averaging over independent copies.
Thus for $R'=.38196Q-\bar\lambda/(T_0-1)$ and $AU\le R'$,
\[
 \Delta\ge\eta b'+(1-\eta)(R'-DU)k_g .
\]
Here $(1-\eta)(R'-AU)(b-k_g)\ge0$ was dropped.
The homogeneous function $\min(\HH(a,b),gb)$ is superadditive.
When $g v(w_+)\ge\HH(1,v(w_+))$, the ratio of present to absent
edge mass is at least $v(w_+)$, so the minimum retains the full edge
entropy. This justifies using the stronger eligible coefficient on
complete edges.

\paragraph{The output term.}
For a subset of directions using $\eta b'$, the sum of their $b'$
bounds below their joint conditional entropy given the complement.
In each layer of this complement remove the empty-row mass first.
Conditional entropy in homogeneous form is nondecreasing in each
mass, and no complete edge meets $\ep$. Set $a_i=m\pi_i$,
$v_i=V(s_i)$, $a=\sum a_i$ in the remaining layer and
$p'=1/(1-\eta)$. Nonnegative relative entropy with reference
probabilities proportional to $v_i^{p'}$ gives
\begin{equation}\label{norm}
 \sum_i D(a_i,v_i)+\eta\left(a\log a-\sum_i a_i\log a_i\right)
 \ge\sum_i v_i-\|v\|_{p'}+D(a,\|v\|_{p'}).
\end{equation}
The difference of norms telescopes over binary merges with gain
$g_\eta(a,b)=a+b-\|(a,b)\|_{p'}$. This function is monotone,
homogeneous and superadditive. With parallel pairs $(a_i,b_i)$ and
positive auxiliary weights $u_i$, H\"older's inequality gives a
combined gain of at least
$\sum_i (u_i/\sum_j u_j)^\eta g_\eta(a_i,b_i)$.

Average over a uniform order of the $r$ low positions, allowing dummy
steps for unused positions. With equal weights, if $j$ directions
precede the given one, the expected number of parallel pairs sharing
its merge among $e$ retained edges is at most
$\min(2^j,1+(e-1)j/(r-1))$ for $r>1$, and is one for $r=1$.
Each other base must differ on at least one already merged coordinate.
Use convex interpolation of $k^{-\eta}$ at positive integers.
The fixed-dimension test keeps at most eight edges per direction
including the mark. For five edges choose representatives from
$D\setminus A,B\setminus C,C\setminus B$ in \eqref{directions}.
On these columns the base masks are $0,1,3,5,7$. The weighted test
assigns them respective weights $1,1,6,6,14$. Include any outside
representatives in the random order for comparison only. A pair
sharing a merge must agree on representatives still to come. Sum
the possible weights subject to that restriction to bound the
denominator above. The empty and full subsets of earlier representatives
each have probability $1/4$, and each other subset has probability
$1/12$.

For example, with discount $\delta$ the scaled contribution from an
ordinary edge has the lower bound
\[
 \frac{\alpha_+}{h_+}\HH(F(s),F(s+w))+
 \delta g_\eta(V(s),V(s+w))+\frac{g(s)}r ,
\]
with any negative input term counted separately as above. For the
marked edge use its full mark slack once in place of $g(s)/r$.
Nonnegative contributions scaled by $m$ are valid at scale $M$.
To use \eqref{directions}, shift the two lower base expressions by
$+\kappa s/2$ and two upper ones by $-\kappa s$, then add
$\kappa(1-w)$. For six edges require $\kappa\le2t/r$ so at most
$t\sigma/r$ is used. With five edges no degree slack is needed.
The remaining ordinary edges can always be used unshifted.

\paragraph{Marks and middle positions.}
Increase low mark slacks by $\rho w$ and the others by $\lambda_* w$,
where $\lambda_*\ge\max(0,\rho)$. If $L_*\ge0$ is a common lower bound
on $\ell(w)+\lambda_* w$, retain outside the low positions
\[
 (n-r)L_*-\lambda_*+(\lambda_*-\rho)l .
\]
This follows by subtracting the total increase and using $\omega\ge l$.
For $\rho<0$ take the right endpoint of a weight cell in a lower bound
on $\rho w$.

One can add $ab$ with $a=.830$ to each $M\Delta$ after the prefix
and deduct $a(H(X)-H_I)$ in total. On adjusted triples $Md\ge a$
allows the deduction to be replaced, using \eqref{reserve}, by
$a(H(X)-H_0)$. An empty list leaves three extra middle positions,
an unadjusted pair one. Their estimates must cover the corresponding
deficit $a(H_0-H_I)_+$ or the credit is reduced. The
\src{rows/weighted.md}{middle-position calculation} applies
\eqref{scalar} with $d'=0$ on intervals of width $.00025$.
For intervals starting below $.008$ it can use the marked edge
in \eqref{norm}, subtracting any mark slack already counted. These
merges take place after the low positions. At each such step only
one pair is used, so monotonicity gives its full gain even when
several marks share the top.

\section{Retesting the total input entropy}
We now explain the extra test for $n=15$, $601\le m\le651$.
Keep fixed the prefix, suffix order, $r$, output fraction and a cell
$[l,u]$ for the total low weight. Write $B_*$ for the target after
any $Mc_*$ deduction and $\mathcal L_*$ for the left side of
\eqref{target} with the same deduction. Write $A_*$ for the fixed
part of its lower bound, including the high and middle positions,
outside marks and prefix corrections. For each low position put
\[
 D_j=M\Delta_j+\ell(w_j)+\rho w_j .
\]
A trial value $z_j$ is supported if either $D_j\ge z_j$ or the edge
calculation gives $z_j$ whenever $D_j<z_j$. In the latter case one
may tighten the entropy ceiling under this local supposition by
\eqref{scalar} and \eqref{amb}. A trial at a larger value also suffices
if its two branches both give the stated lower bound.

\begin{lemma}\label{feedback}
Suppose $b_j\le y_j$ simultaneously, and $z_j$ are supported with
the common choices above. Under $\mathcal L_*\le B_*$, each position
satisfies
\begin{equation}\label{ceiling}
 D_j\le U_j:=B_*-A_*-\sum_i z_i+z_j .
\end{equation}
On a weight cell where $\ell(w_j)+\rho w_j\ge v_j$ and
$\Delta_j\ge s_j b_j$ with $s_j>0$, it follows that
$b_j\le\min(y_j,(U_j-v_j)/(Ms_j))$.
\end{lemma}
\begin{proof}
For any subset of positions require their direct expressions $D_j$.
Of the remaining ones merge precisely those with $D_i<z_i$, using
\eqref{norm} once for the whole subset requiring edges. The fractions
$1/r$ for ordinary slacks and the bounds on degree slack prevent double
counting. The common output fraction and the dummy steps in the average
leave the edge estimates valid for this subset. Use the middle merges
last. Thus $A_*+\sum_i z_i$ remains a lower bound with any prescribed
terms $z_j$ replaced by $D_j$. Prescribing just $j$ gives
\eqref{ceiling}. The second conclusion follows by substitution.
\end{proof}

Discard cells with $v_j>U_j$. Replace $y_j$ by the maximum of the new
bounds over all surviving cells, rounding upwards. If none survives the
branch is impossible. Each update holds under the same supposition.
We can retain earlier lower bounds on the other positions and recompute
$z_j$ with the improved ceiling. Complete the first pass before testing
a sum since $\rho$ may be negative. There is no convergence requirement.

The point of fixing the dimension is that updated ceilings also constrain
the entropy of the entire input. Put
\[
 H_-=\log(m_0h_-)+1.78p_-+3.27W_--L\log L/(m_0h_-),
 \qquad C=h_2(p_+).
\]
Every marginal has entropy at most $C$. By \eqref{entropy} and the chain
rule the necessary inequality is
\begin{equation}\label{retest}
 H_-\le H(X)\le(15-r)C+\sum_{j=1}^r y_j .
\end{equation}
Test this with $y_j=\theta_j$ initially and again after each completed
pass. A strict violation rules out the branch. Its gap is measured in
nats and is never added to a lower bound on $\mathcal L_*$.
Every interval of total weight must pass, although different intervals
can pass for different reasons.

\section{The certificates and conclusion}

The initial cover in~\cite{archive} consists of 1,797 closed boxes
together with 49 discarded boxes in
$[0,.5]\times[.07,1]\times[0,.5]$ for $(p,h,W)$. Disjoint interiors
and volume equality give coverage, since a nonempty relatively open
complement would have positive volume. Discards violate $p^2\le W\le p$.
The first five lines of the table in Section~1 use 1,801 boxes after
subdivision. The \src{rows/ranged.txt}{four stage transcripts} give
$7{,}833$, $8{,}351$, $9{,}608$ and $9{,}776$ tests by low count.
The \src{rows/weighted-exact.txt}{weighted transcript} gives $9{,}896$.
All these tests give strict exclusions.

For the last line, use the 1,815 boxes defined by the
\src{rows/lift.json}{refined parameters} with the following twelve
changes to the prefix deductions. Indices start at zero. Take
$H_0=1.500$ at comparison 7 and $1.650$ elsewhere in this table.
Here the applied row may be an extension of the stated comparison.
\begin{center}
\small
\begin{tabular}{@{}rrrr@{\hspace{2em}}rrrr@{}}
\toprule
Box & Comparison & Row & $10^6c_*$ & Box & Comparison & Row & $10^6c_*$\\
\midrule
199&20&20&1400&290&95&95&1700\\
215&105&105&1300&293&122&122&1400\\
248&150&150&1100&312&151&151&1300\\
253&143&143&1100&401&135&325&2430\\
263&121&121&1400&413&96&96&1600\\
284&134&315&1250&798&7&7&1900\\
\bottomrule
\end{tabular}
\end{center}
Comparisons 134, 135, 143 and 150 use earlier parameters. The other
eight are checked by \src{rows/fifteen-exact.txt}{integer division} and
\src{rows/fifteen-split.txt}{split products}, traversing 1,414,608 and
1,414,660 nodes, respectively. The
\src{rows/fifteen-audit.txt}{rational audit} checks the empty-row
correction, entropy floors and zero additional dimension credit.

The \src{rows/fifteen-suffix.txt}{final computation} excludes 579 boxes
directly. Of the others, 554 use six positions only, eight use seven
only and 674 test both lengths. In the last group seven six-position
targets are already negative. Thus the number of tests by low count is
\[
 554\cdot7+8\cdot8+674\cdot8+667\cdot7=14{,}003.
\]
There are 674 separate checks of \eqref{zero}. The initial entropy bound
excludes 682 tests. Of 212 tests reaching the individual ceiling methods,
76 use updated \eqref{retest} on at least one interval of total weight.
For example, disabling the retest in the archived calculation leaves
box 185 unresolved at $k=r=6$. Only the sign of an excess is used.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm}]
The final line excludes the last 26 odd sizes from 601 to 651 for
$n=15$. Together with the preceding lines and the small-ground
results this contradicts the existence of the normalized minimum.
By parity this excludes every strict counterexample through size 652.

For the degree assertion use the deletion argument of~\cite{long}.
In any strict counterexample merge equal columns. There are at least
three remaining columns by the small-ground results. Let $c_3$ be the
third-largest degree. While some point has degree greater than $c_3$,
delete a row minimal among rows containing that point. Such a row
cannot be the union of two retained rows, since one of them would
be smaller and contain the point. Each deletion decreases the total
degree excess above $c_3$ by at least one. Initially that excess is
at most $m-1-2c_3$ since the two largest degrees sum to less than
$m$. Thus at least $2c_3+1$ rows survive. Delete inclusion-minimal
rows until exactly $2c_3+1$ remain. All degrees are at most $c_3$
and the union is nonempty since $c_3\ge1$. The size assertion gives
$2c_3+1\ge653$, as required.
\end{proof}

\section{Reproduction and limits of verification}
Use the \href{https://github.com/shenhuang343/frankl/tree/\rev}{pinned source tree}
of \texttt{shenhuang343/frankl} at revision
\begin{center}\small\texttt{\rev}\end{center}
All source links in this paper use that revision. The archived
technical note and data are identified by~\cite{archive}. Run the commands below from the repository root with Bash, Node.js 18
or later, Python 3.10 or later and a C++20 compiler.

\paragraph{Prerequisites.}
The last interval is an incremental computation. The accompanying
\src{free/verification.md}{free-set checks},
\src{free/trace.md}{local counts},
\src{rows/small.md}{four-table and small-ground checks} and
\src{rows/fourteen.md}{fourteen-point reproduction} specify the
structural inputs. For the entropy comparisons follow the
\src{rows/verification.md}{verification guide}, including the 104 base
comparisons, the amended comparisons, the scalar and weighted tests,
and the comparison parameters reused from the two extensions. Use
the local calculations in \src{rows/range.md}{the four ranges} and
\src{rows/weighted.md}{the weighted interval}. Older statements in
those files that assume a fifteen-point theorem are unnecessary for
the case split of Section~1.

After the local structural checks, the principal numerical steps
before the last interval can be run as follows.
{\footnotesize
\begin{verbatim}
set -euo pipefail
node rows/triples.cjs --exact | diff -u rows/triples-exact.txt -
node rows/triple-tests.cjs --exact
node rows/range.cjs --exact | diff -u rows/ranged.txt -
node rows/weighted.cjs --exact | diff -u rows/weighted-exact.txt -
node rows/eighth.cjs --comparisons --exact | diff -u rows/eighth-exact.txt -
node rows/lift.cjs --comparisons --exact | diff -u rows/lift-exact.txt -
\end{verbatim}
}

\paragraph{Fixed fifteen-column interval.}
The following commands reproduce only the additional computation
for $601\le m\le651$ and compare with the archived records.
{\footnotesize
\begin{verbatim}
set -euo pipefail
work=$(mktemp -d)
node rows/fifteen.cjs --test
node rows/fifteen.cjs --comparisons --exact | diff -u rows/fifteen-exact.txt -
node rows/fifteen.cjs --comparisons --split | diff -u rows/fifteen-split.txt -
node rows/fifteen.cjs --stream --exact > "$work/boxes"
node rows/fifteen.cjs --stream --split | cmp "$work/boxes" -
sha256sum "$work/boxes"
node rows/fifteen.cjs --ledger | python3 -IBS rows/lift.py --fifteen "$work/boxes" \
    | diff -u rows/fifteen-audit.txt -
g++ -std=c++20 -O3 -Wall -Wextra -Werror \
    -fsanitize=signed-integer-overflow,integer-divide-by-zero \
    -fno-sanitize-recover=all rows/suffix.cpp -o "$work/suffix"
"$work/suffix" --fifteen < "$work/boxes" | diff -u rows/fifteen-suffix.txt -
"$work/suffix" --fifteen --scan < "$work/boxes" | diff -u rows/fifteen-suffix.txt -
\end{verbatim}
}
\noindent
The SHA-256 digest of the generated row stream with LF line endings is
\begin{center}\small\texttt{2eb88d9493f94d24de9724bdd9d23409ee936f9769509a7f9d5c00f36050cb3f}.\end{center}
The two suffix runs compare a lower envelope with a direct scan of
affine minima. They share the row functions and the entropy estimates.
Agreement checks the implementation of the minimization. It cannot
establish the correspondence of the finite inequalities to the
mathematical hypotheses.

\paragraph{Directed bounds.}
The \src{rows/verification.md}{arithmetic notes} give the error allowances
for the row extrema and the elementary functions. For example, on the
score grid of denominator $N=4000$ the bound $P''\ge-2B$ permits
multiplication of the largest mesh value of $V$ by $\exp(B/(4N^2))$
to get a global upper bound. If the upper comparison function for $J$
has second derivative bounded below by $-C$, both mesh maxima defining
$c_0,c_2$ receive the addition $C/(8N^2)$. Subtracting the linear
mark adjustment leaves this curvature bound unchanged. The integer
row calculation uses units of $10^{-11}$ with outward bounds.
After reducing the logarithm argument to $[1,2)$ by powers of two,
it uses the odd series for $2\operatorname{arctanh}((x-1)/(x+1))$
through degree 33. The verification notes include the tail and rounding
bounds. Search heuristics can choose a candidate, but the final
inequality must hold on the whole cell.

\paragraph{Formalization.}
The \src{formal/README.md}{Lean inventory} records partial results.
In particular, \src{formal/Frankl/EmptyTilt.lean}{EmptyTilt} treats
the exceptional numerator, \src{formal/Frankl/WeightedBit.lean}{WeightedBit}
treats the weighted entropy implication given its diagonal hypothesis,
and \src{formal/Frankl/FeedbackEntropy.lean}{FeedbackEntropy} treats
iteration and the total entropy test under local and joint hypotheses.
The full theorem has no end-to-end Lean verification. The complete
mathematical argument and its numerical implementation require
independent review.

\paragraph{AI disclosure.}
OpenAI Codex generated most of the text and contributed to the mathematical arguments, proof
formalization and verification code.
The project credit is Shenhao Huang with Codex.
This research draft has not undergone independent human peer review.

\end{document}